\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,top=29mm,bottom=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal Gaussian energy minimization at the deep holes of E6* and the Coxeter-Todd lattice K12},
 pdfauthor={Shiwei Chen},pdfsubject={Lattice polarization and shifted theta functions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\HH}{\mathcal H}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dif}{\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[Gaussian minima on $E_6^*$ and $K_{12}$]{Universal Gaussian energy minimization at the deep holes
of $E_6^*$ and the Coxeter--Todd lattice $K_{12}$}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}. Version 1.0.0.}
\date{December 20, 2026}
\subjclass[2020]{Primary 52C07, 11H31. Secondary 11F27, 42B05, 58J52}
\keywords{Lattice polarization, Gaussian energy, deep hole, universal cold spot,
theta function, Coxeter--Todd lattice}

\begin{document}
\begin{abstract}
We determine the minimum of the translated Gaussian sum on the dual
root lattice $E_6^*$ and the Coxeter--Todd lattice $K_{12}$ for every
positive Gaussian parameter. The minimizers are precisely the deep
holes, comprising respectively 80 and 252 classes modulo periods.
All minima have positive definite Hessian. This answers two cases of
the universality question of Bachoc, Moustrou, Vallentin and Zimmermann.
For $E_6^*$ we reduce to a simplex and control the interpolation error
of a seven-shell Fourier polynomial by an upper bound on its Hessian.
For $K_{12}$ a nine-dimensional algebra of relations on the minimal
vectors gives a lower bound in terms of a sum of squares and a variance.
For steeper Gaussians we use exponential moment inequalities and, in
dimension twelve, supporting planes on a finite cover. The finite parts
of the proofs have integer and rational certificates.
\end{abstract}
\maketitle

\section{The two polarization problems}\label{sec:intro}

For a full lattice $\Lambda\subset\R^n$, consider the function on
$\R^n/\Lambda$ given by
\[
 \Phi_\Lambda(x;s)=\sum_{v\in\Lambda}\exp(-s|x-v|^2),\qquad s>0.
\]
A \emph{deep hole} maximizes $\dist(x,\Lambda)$, and a \emph{cold spot}
minimizes $\Phi_\Lambda(\,\cdot\,;s)$. A cold spot is called stable if it
remains a minimum for all sufficiently large $s$, and universal if it
does so for every $s>0$. Bachoc, Moustrou, Vallentin and
Zimmermann \cite[Theorem 1.2 and Section 4]{BMVZ} proved stability for
the two lattices considered here. Their Section 1.6 asks whether the
stable examples are universal. The following theorems give affirmative
answers for both lattices, including the equality cases at each scale.
We use $\Lambda^*=\{y:\ip{y}{\Lambda}\subset\Z\}$ and the determinant
of a lattice means the square of its covolume.

\begin{theorem}[Dual root lattice]\label{thm:E}
Normalize $Q=E_6$ to have roots of squared length two. For each $s>0$
the set of global minimizers of $\Phi_{Q^*}(\,\cdot\,;s)$ is
\[
             \HH_E=\{v/3\bmod Q^*:v\in Q,\ |v|^2=6\}.
\]
These are the 80 deep-hole classes, forming a single Weyl orbit.
Each has squared distance $2/3$ from $Q^*$ and nine nearest points.
Each class has nine representatives in the displayed parametrization.
The Hessian of the potential is positive definite at each of them.
\end{theorem}

\begin{theorem}[Coxeter--Todd lattice]\label{thm:K}
Let $K=K_{12}$ have minimum squared length four and determinant $729$.
For each $s>0$ the set of global minimizers of $\Phi_K(\,\cdot\,;s)$ is
\[
         \HH_K=\{c\in K^*/K:|c|^2\equiv8/3\pmod{2}\}.
\]
These are the 252 deep-hole classes, forming a single isometry orbit.
Each has squared distance $8/3$ from $K$ and 81 nearest points.
The Hessian is positive definite at each minimum. The sum of the
characters indexed by the shortest vectors of $K^*$ has minimum
$-54$ with exactly the same equality set.
\end{theorem}

The condition on $|c|^2$ is well defined since $K$ is even.
For either lattice the strict local conclusion means that for fixed
$s>0$ and a hole $c$ the difference at $c+u$ from the minimum is
at least $b_s|u|^2$ for all sufficiently small $u$, with $b_s>0$.
The origin is the unique maximum modulo periods, as follows at once
from the positive Fourier coefficients in \eqref{eq:poisson}.

\begin{corollary}[Positive mixtures and spectra]\label{cor:zeta}
Let $\Lambda$ be either lattice in Theorems~\ref{thm:E}
and~\ref{thm:K}, with deep-hole set $\HH$. Fix $c\in\HH$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Let $\mu$ be a nonzero positive Borel measure on $(0,\infty)$
such that $\int\Phi_\Lambda(c;s)\,\dif\mu(s)<\infty$. Then the potential
with kernel $f(|x-v|^2)$, where $f(t)=\int\e^{-st}\,\dif\mu(s)$,
has precisely $\HH$ as its minimum set. Other values may be infinite.
This includes completely monotone kernels in the squared distance
under the same convergence hypothesis.
\item For $x\notin\Lambda$ write
$Z_x(z)=\sum_{v\in\Lambda}|v-x|^{-2z}$ initially for $\Re z>n/2$.
For real $z>0$, the continued difference $Z_x(z)-Z_c(z)$ is strictly
positive if $x\bmod\Lambda\notin\HH$, including the difference of finite
parts at $n/2$. On $\R^n/\Lambda^*$, the Laplacian $\Delta_x$ twisted
by the character $w\mapsto\e^{2\pi i\ip{w}{x}}$ has spectral zeta function
$\zeta_x(z)=(4\pi^2)^{-z}Z_x(z)$. Among nontrivial twists the heat trace
is minimized at every time and the zeta determinant is maximized
precisely on $\HH$.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof assuming the two theorems]
Tonelli's theorem integrates the strict pointwise comparison in (i).
The finiteness assumption implies local finiteness of $\mu$, and a
constant positive term from scale zero would give a divergent lattice sum.
The Laplace representation of completely monotone functions gives the
last assertion of (i).

The twisted frequencies are $v+x$, $v\in\Lambda$, so the heat trace
is $\Phi_\Lambda(x;4\pi^2 t)$. Subtract the trace at $c$, obtaining
$H_x(t)$. Both traces decay exponentially at infinity since the twists
are nontrivial. At zero, cancellation of the constant Fourier term in
\eqref{eq:poisson} gives decay of the difference faster than every power.
Thus
\[
 \zeta_x(z)-\zeta_c(z)=
 \frac1{\Gamma(z)}\int_0^\infty H_x(t)t^{z-1}\,\dif t
\]
by termwise integration in the convergence half-plane and continuation.
The integral is entire and strictly positive on the real axis for a
nonhole. This proves the zeta comparison, and $1/\Gamma(z)=z+O(z^2)$
gives the sign
\[
 \log\frac{\det_\zeta\Delta_x}{\det_\zeta\Delta_c}
 =-\big(\zeta_x'(0)-\zeta_c'(0)\big)
 =-\int_0^\infty H_x(t)\,\frac{\dif t}{t}<0.
\]
At another hole the difference vanishes identically. The trivial
character has a zero mode and is excluded throughout (ii).
\end{proof}

\subsection{Relation to earlier work}
The variable here is the translation of one copy of a fixed lattice
relative to another. This also determines their least cross energy per
site. The sharp configurations of Cohn and Kumar \cite{CK} concern
pair energy on spheres. The universal optimality theorem of Cohn,
Kumar, Miller, Radchenko and Viazovska \cite{CKMRV} compares point
configurations at fixed density. Neither of our theorems optimizes the
choice of lattice.

Folkerts \cite[Theorem 1.1]{Folkerts} obtained universal cold spots for
$E_6,E_8,E_7^*,BW_{16}$ and $D_n^+$ for even $n\ge8$.
For $E_6$ the ternary glue is a repetition code. Duality replaces it by
a parity code. Poisson summation sends a translation to a character
weight, so the spatial inequality for $E_6$ gives no translated Gaussian
inequality on $E_6^*$. There is also a specific obstruction to applying
the projection argument of \cite[Proposition 6.1]{Folkerts}. In the
usual $E_6\oplus A_2$ decomposition of $E_8$, the three glue pairs
project to $E_6^*$ with complementary cosets of $A_2$ in $A_2^*$.
Equal complementary Gaussian profiles would force equal nearest
distances to all three cosets by taking $s\to\infty$. Their common
square would then be at most $2/9$, the squared covering radius of
$A_2^*$ (a triangular lattice of edge $\sqrt{2/3}$). By the covering
calculation below, every point of such a slice has squared distance to
$E_8$ at most $2/9+2/3<1$. The slice misses the deep holes of $E_8$,
whose squared radius is one.

For $K$ the single type of deepest hole and its radius go back to
Conway and Sloane \cite[Corollary 7]{CS}. Pook-Kolb, Allen and Agrell
\cite[Section 4.1, Table 2]{PKA} give the eight Voronoi vertex types,
including the $20\,412$ farthest vertices incident to one lattice point.
We recover the geometry directly and use no group order or Voronoi
classification.

\subsection{Strategy and elementary bounds}\label{sec:tools}
For a fixed lattice we suppress its subscript. The Fourier transform
of the Gaussian and Poisson summation give
\begin{equation}\label{eq:poisson}
 \Phi(x;s)=\frac{(\pi/s)^{n/2}}{\vol(\R^n/\Lambda)}
 \sum_{\xi\in\Lambda^*}\e^{-\pi^2|\xi|^2/s}
                    \cos(2\pi\ip{\xi}{x}).
\end{equation}
All the Gaussian series here converge locally uniformly with their
spatial derivatives at positive scale. We use two closed ranges meeting
at an explicit parameter $a$. Up to $a$, factoring out the first
nonconstant Gaussian coefficient leaves seven dual shells and a small
tail. In both problems some higher shell favors a competitor. We bound
the seven shells together, by interpolation for $E_6^*$ and by a
quadratic form in the phases for $K$. From $a$ onwards we work in
physical space. In each proof an inequality at $a$ propagates to
\emph{all} larger parameters.

We record three conventions used to certify the estimates.
For $\gamma,k,z\ge1$,
\begin{equation}\label{eq:extrap}
 [1+k(z-1)]^\gamma\ge1+k(z^\gamma-1).
\end{equation}
Indeed $z$ is a convex combination of $1$ and $1+k(z-1)$ with weight
$1/k$ on the latter. An additional nonnegative summand inside the power
survives outside it since the derivative on $[1,\infty)$ is at least one.

For a polynomial of degree at most $D$ in $t\in[0,1]$ we use the basis
$\binom Di t^i(1-t)^{D-i}$. Its entries are nonnegative and sum to one.
In this basis $t^j$ has coefficient $\binom ij/\binom Dj$ at $i$,
by the binomial theorem. We apply this rule successively in two
variables, or after affine rescaling of an interval. Polynomial
identities of degree at most $D$ need only $D+1$ distinct evaluations.
For inequalities we use the full list of Bernstein coefficients, with
exact interpolation when we start from values.

Finally put $\pi_0=31415926535897932/10^{16}$. The bounds
$\pi_0<\pi<\pi_0+10^{-16}$ follow from
$\pi=16\arctan(1/5)-4\arctan(1/239)$ by alternating sums with $16,17$
and $6,7$ terms respectively. In particular $\pi^2<10$.
The rational calculations described below are implemented in the
accompanying source files, with an index in Section~\ref{sec:replay}.

\section{The dual of the root lattice}\label{sec:egeometry}

\subsection{Three planes}
In the plane of trace-zero triples take $A=A_2=\Z^3\cap\one^\perp$
and $w_j=e_j-\one/3$. The cosets of $A$ in $A^*$ have representatives
$0,w_1,-w_1$ with respective labels $0,1,-1$ in $\F_3$.
In three orthogonal copies of this plane write
\[
 \begin{aligned}
 Q&=\{v\in(A^*)^3:\text{the three labels are equal}\},\\
 L&=\{v\in(A^*)^3:\text{the three labels sum to zero}\}.
 \end{aligned}
\]
The determinant of $Q$ is $3^3/3^2=3$. Take $e_1-e_2,e_2-e_3$
on each of the first two planes, $e_1-e_2$ on the third, and
$-(w_1,w_1,w_1)$. Their Gram matrix is the $E_6$ Cartan matrix
of determinant three, so they generate $Q=E_6$. Since $|w_1|^2=2/3$,
the annihilator of the repetition code gives $L=Q^*$.
The roots are the 18 single-plane roots and the 54 triples
$\pm(w_i,w_j,w_k)$.

Fix $c=(w_1,0,0)$. The labels on $c+L$ sum to one. Its shortest
vectors are the nine choices of a single $w_j$ in one plane.
If $a_s$ and $b_s$ denote the Gaussian masses of $A$ and $w_1+A$,
respectively, the nine label triples give
\begin{equation}\label{eq:Emass}
                 \Phi_L(c;s)=3a_s^2b_s+3a_sb_s^2+3b_s^3.
\end{equation}
Permutations in each triple and permutations of the planes preserve
$c+L$. Thus every shell has zero centroid and scalar second moment.
Indeed the former permutations kill the mixed blocks and force a scalar
on each plane, and the latter equate the scalars. The polynomial
$C(u)=\sum_{i,j}u_{ij}^3$ is harmonic since the plane Laplacian on
each block gives a multiple of the coordinate sum. Its sum on the
nearest shell is two. Thus the nearest shell is a spherical two-design and fails the
degree-three moment condition.

\subsection{A simplex from affine reflections}
Choose an image of an arbitrary point under the Weyl group and
translations by $L$ closest to $c$, and write it as $c+u$. This is
possible because the Weyl group is finite and preserves $L$. Put
$m_i=\max_j u_{ij}$. Then
\begin{equation}\label{eq:budget}
                           \sum_{i=1}^3 m_i\le1/3 .
\end{equation}
In fact choose $\rho=(w_{j_1},w_{j_2},w_{j_3})$ with
$\ip{\rho}{u}=\sum_i m_i$. Since $\ip{\rho}{c}\equiv2/3\bmod1$,
reflection in the wall $\ip{\rho}{z}=\ip{\rho}{c}+1/3$ is a root
reflection followed by an integral multiple of $\rho\in Q\subset L$.
If $\ip{\rho}{u}>1/3$, the wall strictly separates the point from
$c$. Reflection decreases the squared distance by
$2(\ip{\rho}{u}-1/3)/3$, a contradiction.

Sorting each triple in decreasing order preserves the shifted
problem. Write
\[
 u_i=x_i A_0+y_i B_0,\qquad A_0=(1,1,-2)/3,\quad B_0=(2,-1,-1)/6 .
\]
Here $x_i=u_{i2}-u_{i3}$, $y_i=2(u_{i1}-u_{i2})$, so
\[
       x_i,y_i\ge0,\qquad t_i=x_i+y_i=3m_i,\qquad \sum_i t_i\le1 .
\]
With $r=|u|$, $d_i=-\min_j u_{ij}$ and $d=\max_i d_i$, summation
of $(m_i-u_{ij})(u_{ij}+d_i)\ge0$ yields
$r^2\le3\sum_i m_i d_i\le d$. One of the nine shortest vectors in
$c+L$ has pairing $-d$ with $u$. Consequently
\[
      \dist(c+u,L)^2\le 2/3+r^2-2d\le2/3-d .
\]
Thus the deep holes are precisely the orbit of $c$ modulo periods.

Here are the finite details identifying this orbit. Store each block of
$v\in Q$ by $3v_i=(X,Y,-X-Y)$ with $X\equiv Y\bmod3$ and label
$-X\bmod3$. To enumerate $|v|^2\le24$, bound each coordinate in
absolute value by $\lfloor\sqrt{216}\rfloor$, combine blocks of equal
label, and retain total integer square at most 216. For a point $p/9$
use the key
\[
              \big(\ip{p}{3\rho}\bmod27\big)_{\rho\text{ a root}}.
\]
Equality of keys is exactly equality modulo $L$ because the roots
generate $Q$. Starting with $9c$, close the keys under
$p\mapsto p-\ip{p}{3\rho}(3\rho)/9$. There are 80 keys.
The 720 vectors $v$ of squared length six give the identical keys at
$p=3v$, each nine times. These are exhaustive counts in
\texttt{e6\_dual.py}. The deep-hole description in Theorem~\ref{thm:E}
follows.

\section{A two-variable inequality for steep Gaussians on the dual}\label{sec:esteep}

Throughout this section $a=17/2$, $s\ge a$ and $C_0=46/5$. First
\begin{equation}\label{eq:eupper}
 M_s=\e^{2s/3}\Phi_L(c;s)
 \le 9+\frac{27}{275}+\frac{81}{275^2}
                 +\frac{2\cdot729\cdot4^3}{275^3}<C_0.
\end{equation}
Indeed squared lengths in $c+L$ are $2n/3$. Block enumeration with
total integer square at most 18 and label sum one gives the first
three counts $9,27,81$. The minimum separation is at least
$\sqrt{2/3}$. Comparing disjoint balls of half this radius with
the containing ball gives at most $(1+2\sqrt n)^6\le729n^3$ points
at level $n$. The first 18 terms of the positive exponential series
give $\e^{17/3}>275$, and the majorant has successive ratio at most
$(5/4)^3/275<1/2$ from level four.

\begin{lemma}\label{lem:plane}
For $0\le t,w\le1$,
\begin{equation}\label{eq:plane}
 \e^{-2at/3}+2\e^{at/3}\cosh(atw)-3
 \ge C_0 t\big(\e^{at(1+3w^2)/6}-1\big)+\tfrac23t^2.
\end{equation}
\end{lemma}
\begin{proof}
Put $y=w^2$. Truncate the negative exponential at odd degree 11.
Taylor's remainder is nonnegative. Retain total $t$-degree at most 11
in the positive product. On the right, in the exponential through
degree 11 double its last term. This is an upper bound since all
successive ratios from that term on are at most $17/36<1/2$.
More explicitly the resulting difference before subtracting $2t^2/3$
is
\[
 \begin{aligned}
 P(t,y)={}&\sum_{i=1}^{11}t^i
 \left(\frac{(-2a/3)^i}{i!}
       +2\sum_{0\le 2j\le i}
        \frac{(a/3)^{i-2j}a^{2j}y^j}{(i-2j)!(2j)!}\right)\\
 &-C_0t\sum_{i=1}^{11}(1+\one_{i=11})
      \frac{(at/6)^i(1+3y)^i}{i!}.
 \end{aligned}
\]
The constant and linear coefficients vanish. Convert $P/t^2$ to
Bernstein degree 11 in each variable by Section~\ref{sec:tools}.
The least of the 144 entries occurs at $(11,0)$ and is
\[
        \frac{25526566924998056219}{37073145663848448000}>\frac23 .
\]
This rational calculation, implemented in \texttt{steep}, includes
the edges of the square.
\end{proof}

For a nonzero block put $t=t_i$ and $w=x_i/t_i$. Then
\[
 u_i=(t/3,-t/6+tw/2,-t/6-tw/2),\qquad
 |u_i|^2=t^2(1+3w^2)/6 .
\]
Let $H_s=\sum_{i,j}\e^{-2s u_{ij}}$. Summing \eqref{eq:plane}
and applying Jensen with weights $t_i$ and the unused mass at zero gives
\[
 H_a\ge9+C_0(\e^{ar^2}-1)+\tfrac23\sum_i t_i^2 .
\]
Indeed the weighted average of the exponents divided by $a$ is
$\sum_i t_i^2(1+3w_i^2)/6=r^2$ with zero blocks omitted.
The power mean gives $H_s/9\ge(H_a/9)^{s/a}$. Use
\eqref{eq:extrap} with $k=C_0/9=46/45$ and $z=\e^{ar^2}$.
On each remaining shell of $c+L$ the mean exponential of
$-2s\ip{v}{u}$ is at least one by the centroid condition. Thus
\[
 \e^{2s/3}\Phi_L(c+u;s)\ge
 \e^{-sr^2}\left(M_s+C_0(\e^{sr^2}-1)+\tfrac23\sum_i t_i^2\right).
\]
By \eqref{eq:eupper} the right side exceeds $M_s$ for $r>0$ with
strict quadratic growth at zero. This proves the steep part of
Theorem~\ref{thm:E}.

\section{Seven Fourier shells on the six-simplex}\label{sec:efourier}

For $0<s\le17/2$ set $q=\e^{-2\pi^2/s}$. We have $q<1/10$,
since the exponential series through degree 11 at $4\pi_0^2/17$
exceeds ten. For $Q_m=\{v\in Q:|v|^2=2m\}$ let
\[
    N_m=|Q_m|,\qquad S_m(x)=\sum_{v\in Q_m}\cos(2\pi\ip{v}{x}).
\]
The first-shell minimum $-9$ is known from the adjoint trace
calculation in \cite[Section 5 and Appendix B]{DMMV}. At the point
$(0,1/2,-1/2)$ in one plane and zero in the others the first three
values are $(-8,30,-80)$, whereas at $c$ they are $(-9,27,-9)$.
The third shell favors the half-root. We compare the sum in
\eqref{eq:poisson} after dividing its difference by $q$. Define
\[
 F(q,u)=\sum_{m=1}^7 q^{m-1}\big(S_m(c+u)-S_m(c)\big),
 \qquad J(q,u)=F(q,u)-\tfrac3{100}r^2 .
\]

\subsection{A uniform tail and the local estimate}
The block enumeration of Section~\ref{sec:egeometry} gives
\[
 (N_m)_{m=1}^{12}=(72,270,720,936,2160,2214,3600,4590,
                       6552,5184,10800,9360).
\]
Within-plane permutations fix $c$ modulo $L$, so each gradient at $c$
vanishes. The second moment in a unit direction is $2mN_m/6$ by the
plane symmetries. For $0\le q\le1/10$ the omitted difference is bounded
in absolute value by
\begin{equation}\label{eq:etail}
 \begin{aligned}
 r^2\frac{20}3\sum_{m\ge8}mN_m10^{1-m}
 &\le r^2\frac{20}3\left(\sum_{m=8}^{12}mN_m10^{1-m}
       +\frac54\frac{729\cdot13^4}{10^{12}}\right)\\
 &=\frac{1160679843}{40000000000}r^2<\frac3{100}r^2
 \quad(r>0).
 \end{aligned}
\end{equation}
Here we used the second-order Taylor bound, $N_m\le729m^3$ by
packing, and $(14/13)^4/10<1/5$.

Write $c_m=S_m(c)$ and
$\epsilon_v=2\sin(2\pi\ip{v}{c})/\sqrt3$. For $1\le m\le7$ we have
\begin{align*}
 (c_m)&=(-9,27,-9,-117,216,27,-450),\\
 \sum_{v\in Q_m}\epsilon_v\ip{v}{u}^3&=b_m C(u),\\
 (b_m)&=(-18,108,-162,-72,-108,972,720),\\
 \sum_{v\in Q_m}\ip{v}{u}^4&=N_m(2m)^2r^4/16 .
\end{align*}
The second moment with cosine weights is $2mc_m r^2/6$.
To verify these identities, note that the symmetric polynomials of
a trace-zero triple are generated in degrees two and three. Plane
permutations also preserve the phase modulo one. Hence the invariant
cubics are spanned by $C$ and the invariant quartics by
$\sum_i |u_i|^4$ and $\sum_{i<j}|u_i|^2|u_j|^2$. It suffices to
test $u=c$ and, for the quartic, also $u=(w_1,w_1,0)$.
If the first coordinate of $3v$ is $X$, then $\ip{v}{c}=X/3$ and
the sine signs at $X\bmod3=0,1,2$ are $0,1,-1$. In particular the
cubic check sums $\epsilon_v X^3$ to $6b_m$ since $C(c)=2/9$.

The quadratic and cubic terms of $F$ are $A(q)r^2+B(q)C(u)$, where
\[
 A(q)=\frac{(2\pi)^2}6\sum_{m=1}^7(-mc_m)q^{m-1},\qquad
 B(q)=\frac{(2\pi)^3\sqrt3}{12}\sum_{m=1}^7 b_m q^{m-1}.
\]
The two sums have degree-six Bernstein coefficients in $10q$ in
$[21/5,9]$ and $[-18,0]$, respectively. Thus $27<A<60$ and
$|B|<660$. The remainder has magnitude at most $4450r^4$ since
\[
   \frac{40^2}{24}\sum_{m=1}^7\frac{(2m)^2N_m}{16\cdot10^{m-1}}
   <4450.
\]
On a trace-zero triple $d$ one has $\sum_jd_j^4=|d|^4/2$, so the
vector of squares after mean removal has norm $|d|^2/\sqrt6$.
Cauchy--Schwarz, applied also across blocks, gives
$|\sum u_{ij}d_{ij}^2|\le r|d|^2/\sqrt6$ and $|C(u)|\le r^3/\sqrt6$.
It follows for $0<r\le1/20$ that
\begin{equation}\label{eq:innerE}
 J\ge(27-270r-4450r^2-3/100)r^2>2r^2 .
\end{equation}

\subsection{From the corners of a box to its interior}
For any unit vector $d$ we have the upper bound
\begin{equation}\label{eq:hess}
 \tfrac12 D_d^2J\le\min\{1020,\ 60+820r+26700r^2\}.
\end{equation}
The global bound follows from
$20\sum_{m=1}^7(2mN_m/6)10^{1-m}<1020$. For the local bound use the
second derivatives of the quadratic and cubic, the latter contributing
at most $3\cdot660r/\sqrt6$. After one differentiates twice, the
remaining cosine error is bounded by the degree-one Taylor remainder.
In the resulting sum, Cauchy--Schwarz and the fourth moment give
\[
 \sum_{v\in Q_m}\ip{v}{d}^2\ip{v}{u}^2
 \le N_m(2m)^2r^2/16 .
\]
The cost for the half-Hessian is thus at most $6\cdot4450r^2$.
The quadratic subtracted in $J$ only decreases this upper bound.

At denominator $D$ use boxes
\[
 x_i\in[a_i,a_i+1]/(2D),\qquad y_i\in[b_i,b_i+1]/D,\qquad a_i,b_i\ge0
\]
with integral indices. Each of the six edges has squared length
$1/(6D^2)$. At the vertex indexed by pairs $(a_i,b_i)$,
\begin{equation}\label{eq:enorm}
     r^2=\frac1{6D^2}\sum_i(a_i^2+a_i b_i+b_i^2).
\end{equation}
The largest radius in a box occurs at its upper corner. Independently
round the six coordinates to their endpoints with probabilities
preserving the means. For the resulting vertex $V$, we have
$\E V=u$ and $\E|V-u|^2\le1/(4D^2)$. The cross terms have expectation
zero by independence, including those from the oblique edges.
If $\tfrac12D_d^2J\le4B_*$ throughout the box, Taylor's upper bound
at $u$ averaged over $V$ gives
\begin{equation}\label{eq:round}
       J(q,u)\ge\E J(q,V)-B_*/D^2
                  \ge\min_{v\text{ vertex}}J(q,v)-B_*/D^2 .
\end{equation}
We take $B_*=255$ globally and decrease it according to the following
table whenever the whole box has $r\le1/h$, using the smallest
applicable bound. The entries follow from \eqref{eq:hess}.
\[
 \begin{array}{c|rrrrr}
 h&6&8&10&12&16\\ \hline
 B_*&245&150&105&80&56
 \end{array}
\]
Boxes contained in $r\le1/20$ use \eqref{eq:innerE} directly.

\subsection{Exact lower bounds at vertices}\label{sec:vertices}
The following procedure avoids evaluating a long trigonometric sum
at each vertex. On a single plane let $A_i$ be the series
$\sum_v\e^{2\pi i\ip{v}{u_i}}q^{|v|^2/2}$ over $A$, and $B_i$ the
series over $w_1+A$ with exponent lowered by $1/3$. For $S_m(c+u)$
take the coefficient of $q^m$ in
\begin{equation}\label{eq:eglue}
 A_1A_2A_3+2q\Re\big(\e^{4\pi i/3}B_1B_2B_3\big).
\end{equation}
Indeed the integral series are real by inversion, and the two
nonzero glue choices are conjugate. With $3v=(X,Y,Z)$ the phase
in turns is $(Xb_i-Za_i)/(6D)$. The additional rotation may be
applied on any one glue plane. Thus the block profiles require only
the 58 triples of square at most 126 with $X\bmod3$ equal to 0 or 2.

Use scale $S=10^{11}$. Fold the cosine argument into $[0,\pi]$,
substitute $\pi_0$ and use the degree-28 polynomial. The next odd
coefficient vanishes, so the error before flooring is at most
$(22/7)^{30}/30!+10^{-16}<1/S$. A quarter turn gives the sines
since $D$ is even. Flooring each real component at scale $S$ therefore
costs less than $2/S$ in all. The real part of a product of three
phases is a sum of four real products. Telescoping each gives total
error at most $4\cdot3\cdot(2/S)(1+1/S)^2<28/S$.
As $N_m\le3600$ through shell seven, the error in the divided
polynomial is uniformly below $28\cdot3600\cdot10/(9S)<10^{-5}$.

In the computation each list of integer coefficients $(a_j)$ is
stored as $\sum a_j P^j$ with $P=2^{128}$. Multiplication implements
convolution. Remove the integral constant in \eqref{eq:eglue}
by nearest-integer division by $P$ before adding the rotated product.
Successively take the centered residue modulo $P$ and divide out the
digit. All needed signed coefficients before subtracting the hole
values are bounded by
\[
                   4\cdot3600(S+1)^3<2^{127}.
\]
Thus lower digits cannot affect extraction, and higher digits vanish
modulo the relevant power. At $D=16$ direct summation on the seven
shells also checks the product calculation for the pairs
$(2,1),(1,3),(5,2)$.

Subtract $c_mS^3$ from the seven digits and divide by $S^3$, obtaining
coefficients of the approximate $F$ in powers of $q$. If $b$ is the
least degree-six Bernstein coefficient in $10q$, assign the score
\[
              \left\lfloor D^2(b-10^{-5}-3r^2/100)\right\rfloor .
\]
The vertex value of $J$ strictly exceeds the score divided by $D^2$,
even on a rounding tie. Hence scores at least $B_*$ at all corners
give strict positivity on the box by \eqref{eq:round}.

\subsection{Exhaustion of the simplex}
At $D=1$ there are two initial boxes up to permutations of the
three whole pairs, with all pairs $(0,0)$ or just one replaced by
$(1,0)$. They cover $\sum_i t_i<1$ in the nonnegative orthant up to
these permutations. Double $D$ and replace each pair by
$(2a_i+\epsilon_i,2b_i+\eta_i)$ with $\epsilon_i,\eta_i\in\{0,1\}$.
Keep children with $\sum_i(a_i+2b_i)<2D$ in the new indices and
identify permutations of the three pairs. Test each child, splitting
only those for which both the inner test and interpolation fail.
The table gives the complete counts. A vertex is counted once per
denominator up to permutations, and testing a box stops at the first
insufficient score.
\[
 \begin{array}{r|rrrrr}
 \toprule
 D&\text{tested}&\text{inner}&\text{interpolated}&\text{split}&
    \text{vertices tested}\\ \midrule
 2&10&0&0&10&10\\
 4&100&0&8&92&333\\
 8&1877&0&780&1097&7282\\
 16&39513&0&31821&7692&107957\\
 32&388042&3&386100&1939&809720\\
 64&115172&422&114750&0&333775\\ \bottomrule
 \end{array}
\]
Of the $544\,714$ tested boxes, 425 use the small-radius estimate.
There are no outstanding boxes. Each accepted box is closed. The
finite union of these boxes and their permutations covers the open
simplex and hence its closure. This last step uses coverage by closed
sets, so the strict estimates apply on the boundary as well.

Now $J>0$ off the origin, and \eqref{eq:etail} controls the remaining
difference. Taking $q=0$ also gives $S_1(x)>-9$ away from the orbit of $c$.
The local estimate \eqref{eq:innerE} holds in all directions. For the steep proof all sufficiently short displacements
satisfy \eqref{eq:budget} after sorting. Thus both proofs give
positive definite Hessians at $c$ and by symmetry at the entire
orbit. Together with Section~\ref{sec:esteep} this proves
Theorem~\ref{thm:E}.

\section{The geometry of the Coxeter--Todd lattice}\label{sec:kgeometry}

\subsection{An Eisenstein model}
Put $\omega=\e^{2\pi i/3}$, $E=\Z[\omega]$ and
$\delta=1+2\omega$, so $\delta^2=-3$. The squared norm of
$a+b\omega$ is $a^2-ab+b^2$. We identify $E/2E$ with $\F_4$.
Take $K\subset E^6$ to be the inverse image of the hexacode
\[
 (a,b,c,a+b+c,a+\omega b+\omega^2c,a+\omega^2 b+\omega c),
                         \qquad a,b,c\in\F_4 .
\]
For comparison with the generator in \cite[(4.9)--(4.10)]{PKA},
interchange the two halves to put the systematic half first.
The parity matrix has diagonal 1 and off-diagonal $\omega$.
Multiplying on both sides by $\diag(1,\omega^2,\omega^2)$ gives
the matrix above. These changes of units on coordinates preserve
the real metric.

Use real row coordinates in the basis $1,\omega$ on each plane and let
$G$ be twice the Gram matrix, with six diagonal blocks
$\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$.
Of the 64 codewords, $1,45,18$ have respective weights $0,4,6$.
Each nonzero residue contributes odd squared norm and each zero residue
even squared norm. Thus $K$ is even of minimum four, of index 64 in
$E^6$ and determinant $(3/4)^6 64^2=729$. Its generators may be taken
to be the 64 binary coefficient lifts and the twelve doubled basis
vectors. Write $R$ for multiplication by $\omega$ on rows and
$P=I+2R$ for multiplication by $\delta$. On generators $v,w$ the
integer $vPGw^\tr$ is divisible by six. Hence
$K/\delta=\{v/\delta:v\in K\}\subset K^*$ and covolumes give equality.

Reduction of $v$ modulo $\delta$ identifies the class of $v/\delta$
with $\bar v\in\F_3^6$, sending $a+b\omega$ to $a+b\bmod3$.
This map is onto since $2E^6\subset K$, and its kernel on $K$ is
$\delta K$ by index. We have
\begin{equation}\label{eq:residues}
 |v|^2\equiv\wt(\bar v)\pmod3,\qquad
 \ip{v/\delta}{w/\delta}\equiv\bar v\cdot\bar w/3\pmod1
 \qquad(v,w\in K).
\end{equation}
For the pairing, reduce the integral real inner product modulo three
using $G$. The residue dot product is taken modulo three before division.

\subsection{Shell and residue orbits}
Use $K(n)=\{v\in K:|v|^2=n\}$, $N_n=|K(n)|$ in the rest of the paper,
and set $M=K(4)$, $W=K(6)$. Enumeration gives $|M|=756$ and
$|W|=4032$. To enumerate a shell of squared length $n$, form the four
lists of pairs $(a,b)$ modulo two with $a^2-ab+b^2\le n$.
Both coordinates have magnitude at most $\lfloor\sqrt{4n/3}\rfloor$
by completing the square. For each word combine the six lists
subject to the prescribed total norm and, when required, the six
residues modulo $\delta$.

The isometries used in the enumeration are $R$, conjugation followed
by swapping the last two coordinates, and 126 complex line reflections.
For $v\in M$ let $w=vR$. The map negating the complex line of $v$
and fixing its orthogonal complement has matrix
\begin{equation}\label{eq:reflect}
 I-\frac{(2Gv^\tr+Gw^\tr)v+(2Gw^\tr+Gv^\tr)w}{6}.
\end{equation}
This is $I$ minus twice orthogonal projection, using the real Gram
entries $4,4,-2$ of $v,w$. The six unit multiples of $v$ give the
same matrix. The numerator in \eqref{eq:reflect} is divisible by
three. The certificate checks the metric, the involutions and
membership of the images of all lattice generators. In particular
the denominators in the matrices divide two.

Close one vector in each of $M,W$ under these maps. In both cases
the orbit equals the enumerated shell. On numerator residues the
matrices act with 2 inverted modulo three. For a conjugate-linear
map on numerators the corresponding map on $v/\delta$ has an extra
minus sign, itself a lattice isometry. Closing the residues with
one, two and three initial ones and other entries zero gives the
following three complete nonzero orbits. Here $k=v/\delta\bmod K$,
and $S_n$ is defined by \eqref{eq:kpoisson} below.
\begin{equation}\label{eq:restable}
 \begin{array}{c|rrr|rr}
 \toprule
 \wt(\bar v)&\text{classes}&\dist(k,K)^2&\text{nearest points}
              & S_4(k)&S_6(k)\\ \midrule
 1,4&252&4/3&3&27&144\\
 3,6&224&2&18&27&-342\\
 2,5&252&8/3&81&-54&144\\ \bottomrule
 \end{array}
\end{equation}
The sizes sum to $3^6-1$. The last row has
$\binom62 2^2+\binom65 2^5=252$ classes. The possible numerator
lengths follow from evenness, minimum four and \eqref{eq:residues}.
Enumeration for the three initial residues gives the indicated
multiplicities at the least possible lengths. In the last row the
next shell has 1296 points of square $14/3$. The final two columns
are character sums evaluated by \eqref{eq:residues}.

\subsection{Moments used in the covering and energy arguments}
Every shell about $k\in K^*$ has centroid $k$ because $R$ fixes its
class and has no nonzero fixed vector. For the middle row of
\eqref{eq:restable} the nearest vectors relative to $k$ form six
equilateral triples in mutually orthogonal planes. Indeed each vector
of squared length two has inner product $-1$ with its two rotations
and zero with all 15 other vectors, by enumeration. These triangles
positively span the space, giving shallow holes of squared radius two.
The three nearest vectors in the first row span just one plane.

For the last row both of the first two shells relative to $k$ have
the moments of a sphere through degree three. Taking $V$ to be the
matrix of numerator rows of squared length $n=8,14$ for residue
$(1,1,0,0,0,0)$ and $A=VG$, the checks are
\begin{equation}\label{eq:kdesign}
 \one^\tr A=0,\qquad 6A^\tr A=|V|nG,\qquad
 A^\tr\diag(A_{\cdot i})A=0\quad(1\le i\le12).
\end{equation}
Here $|V|$ is the number of rows. Division by $\delta$ is a similarity,
and changing all signs has no effect on these identities.
The 81-point shell has three distances, as the off-diagonal entries
of $VG V^\tr$ are $-8,-2,4$. The degree-three information alone
falls short of the degree-five sharpness hypothesis for three
distances in \cite{CK}.

For every centered shell $K(n)$, the second moment is scalar.
Independent sign changes on the six coordinates and $R$ force an
invariant symmetric form to be scalar on each plane with no mixed
entries. Its operator commutes with \eqref{eq:reflect}, so the scalars
agree on the support of each $v\in M$. Every pair of positions occurs
in a weight-four word, which lifts to a minimal vector by choosing
units on the support. Indeed two words with the same four positions
are proportional, since canceling one entry would give weight at most
three. Thus $45/3=15$ distinct supports occur, exhausting all choices. This proves the assertion. We also need
\begin{equation}\label{eq:fourth}
                  \sum_{v\in M}\ip{v}{u}^4=756\cdot\frac27|u|^4.
\end{equation}
For $A=MG$ with $M$ viewed as a row matrix, the certificate verifies
the second identity of \eqref{eq:kdesign} and
$\sum_v A_{vi}A_{vj}A_{vk}A_{vl}
=288(G_{ij}G_{kl}+G_{ik}G_{jl}+G_{il}G_{jk})$.
Contracting against four copies of $u$ proves \eqref{eq:fourth}.

\begin{proposition}\label{prop:radius}
The squared covering radius of $K$ is $8/3$. The last row of
\eqref{eq:restable} supplies all its deep holes.
\end{proposition}
\begin{proof}
Write $D$ for the covering radius. We know $D^2\ge8/3$. Choose a
farthest point $x=k+u$ with $k$ nearest in $K^*$. By similarity
$r=|u|\le D/\sqrt3$. The case $k\in K$ is impossible. For the
first row of the table the average squared distance to the nearest
points of $k$ gives $D^2\le4/3+D^2/3<D^2$. In the middle row,
some triangular plane receives a projection of $u$ of length at
least $r/\sqrt6$. A vertex of the triangle has inner product at
least $r/\sqrt{12}$ with $u$. By convexity,
\[
 D^2\le2+r^2-r/\sqrt3
 \le\max\{2,2+D^2/3-D/3\}<D^2 .
\]

In the last row take the 81 projections
$t=\ip{v-k}{u}$ for the nearest $v\in K$. They have first and third
moments zero and second moment $b^2=2r^2/9$. For $r>0$ their
maximum strictly exceeds $b$. Otherwise $(b-t)(t+b)^2$ would be
nonnegative with average zero. All projections would then be $\pm b$
with equal multiplicities, impossible for 81 points. Consequently
\[
 D^2<8/3+r^2-2\sqrt2\,r/3
 \le\max\{8/3,8/3+D^2/3-2\sqrt2 D/(3\sqrt3)\}\le D^2.
\]
The final inequality holds with equality of the second entry at
$D=\sqrt{8/3}$ and follows thereafter by subtraction. Hence $r=0$.
The table and \eqref{eq:residues} now give the assertion.
\end{proof}

\subsection{Two exact series}\label{sec:kseries}
Write $A,B$ for the series in an indeterminate $X$ counting squared
lengths on $2E,1+2E$ respectively. All nonzero cosets modulo two are
isometric. For a hole $c$ the word counts and the transitive last
row give
\begin{equation}\label{eq:kseries}
 \sum_n N_n X^n=A^6+45A^2 B^4+18B^6,\qquad
 \Phi_K(c;s)=\frac1{252}\sum_{j\ge0}N_{8+6j}\e^{-s(8+6j)/3}.
\end{equation}
Indeed every numerator of length squared $8+6j$ has residue weight
two or five. For $z_v=\e^{2\pi i\ip{v/\delta}{x}}$ and
$q=\e^{-2\pi^2/(3s)}$, \eqref{eq:poisson} becomes
\begin{equation}\label{eq:kpoisson}
 S_n(x)=\sum_{v\in K(n)}z_v,\qquad
 \Phi_K(x;s)=\frac{(\pi/s)^6}{27}
 \left(1+q^2\sum_{n=4,6,\ldots}q^{n/2-2}S_n(x)\right).
\end{equation}
Each sum $S_n$ is real by inversion. At a hole one has
\[
 S_n(c)=
 \begin{cases}
 -18N_n/252 & n\equiv1\bmod3,\\
 9N_n/252 & n\equiv2\bmod3,\\
 N_{n/3}+8(N_n-N_{n/3})/224 & n\equiv0\bmod3 .
 \end{cases}
\]
For a fixed weight-two residue sum the cubic characters over the
nonzero weight groups congruent to $1,2,0$ modulo three. This gives
$-18,9,8$, respectively, by counting the residues for which the first
two entries sum to zero. Zero residue means membership in $\delta K$.
The first seven values from \eqref{eq:kseries} are
\[
 \begin{array}{c|rrrrrrr}
 n&4&6&8&10&12&14&16\\ \hline
 N_n&756&4032&20412&60480&139860&326592&652428\\
 S_n(c)&-54&144&729&-4320&5724&11664&-46602 .
 \end{array}
\]
Already $S_6$ is smaller at the middle row of \eqref{eq:restable}.

\section{A variance bound for seven shells of the Coxeter--Todd lattice}
\label{sec:algebra}

For $U=M,W$ write $z_U=(z_v)_{v\in U}$ as a column. Let $V_U$ be
the squared norm of its orthogonal projection perpendicular to the
space of vectors constant on each triple $\{v,\omega v,\omega^2v\}$.
We will use the following quantitative lower bound.
\begin{proposition}\label{prop:fourier}
For $0\le q\le1/10$ and $c\in\HH_K$, put
$F_q(x)=\sum_{n=4,6,\ldots,16}q^{n/2-2} S_n(x)$.
For every $x\in\R^{12}$,
\begin{equation}\label{eq:variance}
 F_q(x)-F_q(c)\ge\frac{(S_4(x)+54)^2}{810}+\frac{V_M}{200}.
\end{equation}
\end{proposition}
The square controls the nonhole classes in the dual lattice, where
the variance vanishes. The variance will control excursions from
the dual lattice. We prove the proposition in three steps.

\subsection{Representation by differences}\label{sec:diff}
For two shell vectors $u,v$ write
\[
 g=\ip{u}{v},\quad j=\ip{u}{\omega v},\quad
 h=\tfrac43(g^2+gj+j^2),\qquad \ell(u,v)=100g+h .
\]
Here $h$ is the squared modulus of the Hermitian product. In
particular the label is symmetric and invariant under our unitary
and conjugate-unitary isometries. For the pairs used below $h$ is
integral and less than 100. The labels record information beyond
the real inner product. In particular $g=-2$ on $M$ gives two
different relations.

Use symmetric matrices $B$ on $M$ and $D$ on $W$, and a matrix $C$
with rows in $W$ and columns in $M$. The following lists specify
the entry at each label, with other entries zero.
\[
 \begin{array}{c|rrrrrrrrr}
 \toprule
 \ell&416&204&216&104&0&-96&-196&-184&-384\\
 B&a_0-q^4&b&c_0-\frac{q^6}2&e-\frac{q^4}4&f&g_0&
       \frac{q^4}2&\frac{q^4}2&q^6\\ \bottomrule
 \end{array}
\]
\[
 \begin{array}{c|rrrrrr}
 \toprule
 \ell&-96&204&-196&104&-288&12\\
 C&q^4/12&-q^4/6&q^5/2&-q^5/4&q^6/2&-q^6/2\\ \bottomrule
 \end{array}
 \quad
 \begin{array}{c|rrrr}
 \toprule
 \ell&-196&104&-184&416\\
 D/E_0&2&-1&8&-16\\ \bottomrule
 \end{array}
\]
Here $E_0=q^6/16$ and $D/E_0$ denotes the specified constant matrix
also at zero. Let
\[
 \begin{aligned}
 e&=(q+27q^4)/30+q^4/4, & f&=(q^2+16q^5)/10,\\
 g_0&=(q^3+54E_0+2q^6)/2, & H&=1+432\cdot16E_0+q^6 .
 \end{aligned}
\]
Determine $a_0,b,c_0,d$ by
\begin{equation}\label{eq:gram}
 \begin{pmatrix}1&-10&2&1\\0&-8&-2&1\\1&-8&-2&0\\0&80&2&2\end{pmatrix}
 \begin{pmatrix}a_0\\b\\c_0\\d\end{pmatrix}
 =\begin{pmatrix}20e+20g_0\\27f+16g_0\\-16e+16g_0\\H\end{pmatrix}.
\end{equation}
The fixed matrix is nonsingular by elimination. One way to choose
the equations is to require $Bz_M+d\one=0$ on hole phases, grouping
conjugate residues, and then match the first shell. The first
condition can be checked by writing twice each phase as
$a+b\sqrt{-3}$ with $(a,b)=(2,0),(-1,1),(-1,-1)$ for the three
residues in order. Summing these pairs on the nine relations gives
three profiles, and substituting \eqref{eq:gram} yields $(-2d,0)$
for each weighted sum. We verify the resulting identity directly.
\begin{equation}\label{eq:gramidentity}
 \begin{aligned}
 F_q(x)-F_q(c)={}&54d+2dS_4(x)+z_M^*Bz_M\\
       &+2\Re(z_W^*Cz_M)+z_W^*Dz_W .
 \end{aligned}
\end{equation}

Indeed $\overline{z_v}z_u=z_{u-v}$. For each fixed difference
of squared length $n$, the table gives the multiplicities of the
indicated labels in each ordered shell pair. We write $j^{[r]}$ for
$r$ occurrences of label $j$ and omit multiplicity one. The last
column gives the number of differences of the indicated type.
Only labels in the matrices are needed. We also display zero-weight
mixed labels $312,0$ to specify the count.
\[
 \begin{array}{r|lll|r}
 \toprule
 n&(M,M)&(M,W)&(W,W)&\text{number}\\ \midrule
 4&204^{[80]},216^{[2]}&312^{[160]}&416^{[432]}&756\\
 6&104^{[30]}&204^{[81]}&&4032\\
 8&0^{[10]}&104^{[32]}&&20412\\
 10&(-96)^{[2]}&0^{[12]},12^{[2]}&104^{[54]}&60480\\
 12&(-196)^{[2]}&&&30240\\
 12&(-184)^{[2]}&&&756\\
 12&&(-96)^{[6]}&&108864\\
 14&&-196&&326592\\
 16&-384&&&756\\
 16&&-288&&120960\\
 16&&&(-196)^{[8]}&204120\\
 16&&&(-184)^{[2]}&326592\\ \bottomrule
 \end{array}
\]

Here are details of the exhaustive verification in
\texttt{relations.py}. For every contributing pair of shell types
fix the first vector by transitivity and enumerate the second vectors
of each indicated label. For each resulting difference $t$ of square
$n$, count \emph{all} its representations, in all three columns.
If $|v|^2=l$, then $|v-t|^2=m$ exactly when
$\ip{v}{t}=(n+l-m)/2$. The Hermitian square for $v,v-t$ is the
one for $v,t$ plus $l^2-2l\ip{v}{t}$. Thus each count needs only a
scan of the first shell in its column. A label in a fixed column
determines a single table row. Counting all ordered pairs at the first
listed label of that row and dividing by the multiplicity gives the
last column. These disjoint counts exhaust $N_n$ at each length.
No transitivity assumption on a full difference shell is required.

The opposite mixed order contributes equally by simultaneous
negation and interchange. Weighting every row by the matrix entries,
with factor two in the mixed column and an extra $2d$ at $n=4$,
gives $q^{n/2-2}$ in every case. The constant term in the phases is
$54d+756(a_0-q^4)=-F_q(c)$ by Section~\ref{sec:kseries}.
These polynomial identities have degree at most six by
\eqref{eq:gram}. The certificate evaluates them exactly at $q=j/60$,
$0\le j\le6$. This proves \eqref{eq:gramidentity}.

\subsection{Simultaneous eigenvalues and polynomial bounds}
Let $A_j$ be the zero-one matrix on $M$ of label $j$. The following
table gives the nine joint eigenvalue rows of the $A_j$, keeping
$-196$ and $-184$ separate.
\begin{equation}\label{eq:characters}
\begin{array}{c|rrrrrrrrr}
\toprule
 i&416&204&216&104&0&-96&-196&-184&-384\\ \midrule
 0&1&80&2&160&270&160&80&2&1\\
 1&1&8&2&16&-54&16&8&2&1\\
 2&1&-4&2&-8&18&-8&-4&2&1\\
 3&1&20&-1&-20&0&-20&20&-1&1\\
 4&1&-4&-1&4&0&4&-4&-1&1\\
 5&1&10&-2&-20&0&20&-10&2&-1\\
 6&1&-8&-2&16&0&-16&8&2&-1\\
 7&1&40&1&40&0&-40&-40&-1&-1\\
 8&1&-2&1&-2&0&2&2&-1&-1\\ \bottomrule
\end{array}
\end{equation}
We give the algebra check explicitly. All entries of $M\times M$
belong to exactly one relation, $A_{416}=I$, and the valencies
$k_j$ are row zero. In each of the 81 products $A_jA_l$ fix the
first row and check constancy on the entries of each relation $m$.
By transitivity the resulting integers $p_{jl}^m$ give
$A_jA_l=\sum_m p_{jl}^m A_m$. For every row $\eta$ of
\eqref{eq:characters} verify $\eta_j\eta_l=\sum_m p_{jl}^m\eta_m$.
The rows are pairwise orthogonal with weights $1/k_j$. They
therefore identify the span as an algebra with $\R^9$ under coordinate
multiplication. The relations are linearly independent by disjoint
support. Thus the nine coordinate idempotents act as nonzero
orthogonal projections summing to the identity, accounting for the
entire space.

Row zero corresponds to constants since $\sum_j A_j$ is the all-ones
matrix. The relation $-184$ joins each point to its two rotations.
Thus $(I+A_{-184})/3$ averages on triples, and the perpendicular part
has precisely indices $3,4,7,8$. Both $C$ and $D$ annihilate triple
constants on either side. This is checked by summing the three
entries at rotated column indices for a fixed row in each matrix and
its transpose. Transitivity suffices because the symmetries preserve
the partition into triples.

Let $\lambda_i$ be the eigenvalues of $B$ from the table. Direct
substitution gives $\lambda_0=14d$, $d\ge1/15$ and
\begin{equation}\label{eq:eigenlower}
 (\lambda_1,\ldots,\lambda_8)\ge
 \left(\frac1{10},0,\frac{14}{100},\frac{112}{10000},
                    \frac6{100},0,\frac12,\frac{20}{1000}\right)
\end{equation}
componentwise. Write $C=q^4(C_0+qC_1+q^2C_2)/24$ in this subsection.
The five matrices $\sum_{j+l=m}C_j^\tr C_l$ lie in the same algebra
by the first-row constancy test. Their eigenvalues in columns
$m=0,\ldots,4$, obtained from \eqref{eq:characters}, are zero
except for the following rows.
\[
 \begin{array}{c|rrrrr}
 \toprule
 i&0&1&2&3&4\\ \midrule
 3&34992&-209952&81648&699840&388800\\
 4&11664&-69984&151632&-139968&46656\\
 7&209952&1259712&2356128&1399680&259200\\
 8&5832&34992&29160&-69984&23328\\ \bottomrule
 \end{array}
\]
If these entries are $p_{im}$, the eigenvalue of $C^\tr C$ satisfies
\begin{equation}\label{eq:cross}
          \frac{q^8}{24^2}\sum_{m=0}^4p_{im}q^m
          \le\frac{12}{10^6}\lambda_i \qquad (i=3,4,7,8).
\end{equation}
For clarity, the equality for $\lambda_0$ uses the seven identity
checks above. For $d-1/15$ and all eigenvalue lower bounds,
the least degree-six Bernstein coefficient of each difference
in $10q$ is nonnegative. For the right side minus the left side of
\eqref{eq:cross} the same test uses degree twelve. The implementation
interpolates exactly at $q=j/(10D')$, $0\le j\le D'$, in the
respective degrees $D'=6,12$, and converts all monomials by
Section~\ref{sec:tools}. This certifies the inequalities between
nodes. Finally the absolute row sum of $(D/E_0)^2$ is
$8\,202\,708<(16\cdot180)^2$, by one row product and transitivity on
$W$. Symmetry gives $\|D\|\le180/10^6$ in operator norm.

\subsection{Absorbing the cross term}
The constant component in \eqref{eq:gramidentity} contributes
\[
     54d+2dS_4+\frac{14d}{756}S_4^2=\frac d{54}(S_4+54)^2 .
\]
Let $u,v$ be the perpendicular components of $z_M,z_W$ with respect
to triple averaging, and write $b'=u^*Bu$. By \eqref{eq:cross},
\[
 2|v^*Cu|\le2\sqrt{V_W}\sqrt{12b'/10^6}
       \le b'/4+48V_W/10^6 .
\]
The remaining nonconstant triple components of $B$ are nonnegative.
The $D$ form costs at most $180V_W/10^6$.

We claim $V_W\le12V_M$. Expanding the variance on each triple and
using $(1-\omega)/\delta=\omega^2$ gives
\begin{equation}\label{eq:varcos}
 V_U=\tfrac23\sum_{v\in U}\big(1-\cos(2\pi\ip{v}{x})\big).
\end{equation}
Set $\zeta_v=\e^{2\pi i\ip{v}{x}}$ on $M$. Each vector of $W$ occurs
30 times as a difference on $A_{104}$. Its valency is 160 and its
least eigenvalue is $-20$. Hence, writing $\zeta_{\rm av}$ for the
mean,
\[
 \begin{aligned}
 45 V_W&=160\cdot756-\zeta^*A_{104}\zeta\\
 &\le180\|\zeta-\zeta_{\rm av}\one\|^2
 \le180\|\zeta-\one\|^2=540V_M .
 \end{aligned}
\]
By \eqref{eq:eigenlower}, $b'\ge(112/10000)V_M$. The coefficient
left for $V_M$ is at least
\[
       \frac34\frac{112}{10000}-12\frac{180+48}{10^6}>\frac1{200}.
\]
Since $d/54\ge1/810$, this proves Proposition~\ref{prop:fourier}.

\section{Uniform comparison in the Fourier range}\label{sec:ktail}

Let $k\in K^*$ be nearest to $x$, write $x=k+u$, and set $t=|u|^2$.
By Proposition~\ref{prop:radius}, $0\le t\le8/9$.
For all real $y$ we have the two minorants
\begin{equation}\label{eq:minorants}
 1-\cos(2\pi y)\ge
 \max\left\{19y^2-\frac{200}3y^4,\quad
                 \frac{17}5 y^2\left(\frac78-y^2\right)\right\}.
\end{equation}
The first follows from $1-\cos z\ge z^2/2-z^4/24$, for instance
by integrating the fourth derivative of the difference from zero.
For the second it suffices by evenness and sign to take $0\le y\le1$.
Put $w=\min(y,1-y)$. Using the same Taylor inequality, subtract the
second minorant from $2(3141/1000)^2 w^2-(200/3)w^4$.
On each half of the interval, divide into 32 equal parts. All
degree-four Bernstein coefficients of this difference on each part
are nonnegative, as checked in \texttt{check\_constants}.

As $\ip{v}{k}\in\Z$ for $v\in M$, the second and fourth moments
and \eqref{eq:varcos} give
\begin{equation}\label{eq:lowerv}
 V_M\ge504t\max\left\{\frac{19}3-\frac{134}7t,\quad
                \frac{17}5\left(\frac7{24}-\frac27 t\right)\right\}.
\end{equation}
Here $400/21<134/7$. The first concave quadratic exceeds 54 at
$1/50$ and $1/8$, and the second exceeds 54 at $1/8$ and $8/9$.
Consequently $V_M>54$ on $[1/50,8/9]$.

For $q\in[0,1/10]$ the omitted mass and its weighted analogue obey
\begin{equation}\label{eq:ktail}
 \sum_{n=18,20,\ldots} n^j N_n q^{n/2-2}<
 \begin{cases}13/100& j=0,\\12/5&j=1.\end{cases}
\end{equation}
To reproduce the bounds, convolve the two block series in
\eqref{eq:kseries} through 64. Packing disjoint unit balls gives
$N_n\le(1+\sqrt n)^{12}\le4096 n^6$. From 66 the ratio of successive
majorants is at most $(68/66)^{6+j}/10<1/2$. The rational test
adds $2\cdot4096\cdot66^{6+j}/10^{31}$ to the finite sum at $q=1/10$.

We now compare all shifts.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $1/50\le t\le8/9$, the variance term of
\eqref{eq:variance} exceeds $54/200>26/100$, more than twice the
omitted mass.
\item Suppose $t<1/50$ and $k\bmod K$ is a nonhole.
By \eqref{eq:restable}, including $S_4(0)=756$, we have
$S_4(k)\ge27$. All dual shell gradients vanish at $k$ since
multiplication by $\omega$ fixes it modulo $K$. Taylor's bound
and the scalar second moment give
\[
 S_4(x)+54\ge81-20\frac{4\cdot756}{36}t=81-1680t .
\]
The first term in \eqref{eq:variance} is therefore at least
$(81-1680/50)^2/810>26/100$.
\item Suppose $0<t<1/50$ and $k\bmod K$ is a hole. Compare directly
with $k$, whose shell sums agree with those at $c$. Each dual
frequency $v/\delta$ has squared length $n/3$. The zero gradients
and scalar second moments give
$|S_n(x)-S_n(k)|\le(20/36)nN_nt$. Thus the omitted difference is
bounded in magnitude by $(20/36)(12/5)t$, whereas
\[
 \frac{V_M}{200}\ge\frac{504}{200}
               \left(\frac{19}3-\frac{134}{350}\right)t
          >\frac{20}{36}\frac{12}5 t .
\]
This gives a strict quadratic lower bound near every hole.
\end{enumerate}
Only the holes give equality, even at $q=0$ in the series after
removing the factor $q^2$. This proves the first-shell assertion.
Set $a=57/20$. The degree-24 positive exponential sum at
$2(3141/1000)^2/(3a)$ exceeds ten, so for $0<s\le a$ we indeed
have $q<1/10$. This completes the first range of Theorem~\ref{thm:K}.

\section{Steep Gaussians on the Coxeter--Todd lattice}\label{sec:steepK}

Take $s\ge a=57/20$ and $c\in\HH_K$. By \eqref{eq:kseries},
\begin{equation}\label{eq:massK}
 M_s=\e^{8s/3}\Phi_K(c;s)=81+1296\e^{-2s}+\eta_s,\qquad
        \eta_s<1/10,\quad M_s\le M_a<857/10 .
\end{equation}
Indeed $\e^{2a}>298$ by the first 25 terms. Bound $\eta_s$ by
\[
 \sum_{\substack{20\le n\le64\\n\equiv2\bmod6}}
   \frac{N_n}{252\cdot298^{(n-8)/6}}
        +\frac{2\cdot4096\cdot68^6}{298^{10}} .
\]
This even drops the factor $1/252$ from the tail, whose ratio is
at most $(74/68)^6/298<1/2$. Convolution gives the two stated bounds.

\subsection{The inner half-unit balls}\label{sec:innerK}
Let $x=c+u$ with $0<r=|u|\le1/2$. On each of the first two shells
of radius $l$ about $c$ the mean of $\e^{2s\ip{v-c}{u}}$ is at least
$\cosh(2slr/\sqrt{12})$. In fact interpolate $y\mapsto\e^{2sy}$
by a cubic matching values and first derivatives at
$\pm lr/\sqrt{12}$. By the Hermite remainder the error is the
positive fourth derivative at an intermediate point times
$(y^2-l^2r^2/12)^2/4!$, or zero at a node. The mean of the cubic
is its equal-weight mean at the two nodes by \eqref{eq:kdesign}.
The other shells have zero first moment and give means at least one.

\begin{lemma}\label{lem:radial}
For $s\ge a$ and $0<r\le1/2$,
\begin{equation}\label{eq:cosh}
 81\big(\cosh(2s\sqrt2\,r/3)-1\big)>
                  (81+1/10)(\e^{sr^2}-1).
\end{equation}
\end{lemma}
\begin{proof}
At $s=a$ take the ratio of the two parenthesized differences as
power series in $r^2$. Their coefficient ratios for $j\ge1$ are
\[
         b_j=(8a/9)^j j!/(2j)!,\qquad
         b_{j+1}/b_j=4a/[9(2j+1)]<1.
\]
The ratio of the functions decreases. Indeed in the derivative of a
quotient, after clearing the squared denominator, the terms for
$i>j$ pair with their reverses to give a positive factor times
$(i-j)(b_i-b_j)$. Absolute convergence justifies this pairing.
At $r=1/2$ put $z=a/4$. The rational check is
\[
 81\sum_{j=1}^8\frac{(8az/9)^j}{(2j)!}>
 \frac{811}{10}\left(\sum_{j=1}^{12}\frac{z^j}{j!}
                              +\frac{z^{12}}{12!}\right).
\]
The left side truncates a positive series, and $z/13<1/2$ justifies
the doubled term on the right. This proves the assertion at $a$ with
a uniform strict margin in the ratio. For larger $s$ apply the
power mean to the two opposite exponentials in the hyperbolic cosine
and then \eqref{eq:extrap} with $\gamma=s/a$, $k=811/810$ and
$z=\e^{ar^2}$. This step concerns the scale, independently of the
radial monotonicity.
\end{proof}

Put $m=81+1296\e^{-2s}$. The two-shell bound and monotonicity of
$\cosh$ on the positive axis give
\[
 \e^{8s/3}\Phi_K(c+u;s)\ge
 \e^{-sr^2}\{M_s+m(\cosh(2s\sqrt2\,r/3)-1)\}.
\]
Since $m\ge81$ and $m/810\ge1/10>\eta_s$, \eqref{eq:cosh} makes this
strictly greater than $M_s$ with quadratic slack as $r\to0$.

\subsection{A supporting plane valid for all larger parameters}
Outside these balls we may assume $|x-c|\ge1/2$ for every lift of
every hole. The grid $(\tfrac19 K)/K$ covers the torus by balls of
radius
\begin{equation}\label{eq:gridradius}
            R_0=181444/10^6>\sqrt{8/3}/9
\end{equation}
by Proposition~\ref{prop:radius}. For one center $y$ write $x=y+u$
with $|u|\le R_0$, take any hole $c$, and put $w=y-c$. For any tilt
$h$ choose finitely supported weights satisfying
\[
 0\le p_v\le\e^{-a|y+h-v|^2}\quad(v\in K),\qquad
 Z=\sum_vp_v>0.
\]
Define the two moments
\[
 V=Z^{-1}\sum_vp_v(y-v),\qquad L=Z^{-1}\sum_vp_v|y-v|^2 .
\]
Keeping the corresponding summands and applying Jensen with
probabilities $p_v/Z$ yields
\begin{equation}\label{eq:support}
 \begin{aligned}
 \e^{8s/3}\Phi_K(y+u;s)
 &\ge \sum_v p_v \exp\big(8s/3-s|y+u-v|^2+a|y+h-v|^2\big)\\
 &\ge Z\exp\big(s(8/3-|u|^2-2\ip Vu)
              -(s-a)L+a(2\ip Vh+|h|^2)\big).
 \end{aligned}
\end{equation}
Since $|w+u|\ge1/2$,
we have $-2\ip wu\le |w|^2+R_0^2-1/4$. Adding this constraint
with any multiplier $\beta\ge0$ gives
\[
 |u|^2+2\ip Vu\le
 T=R_0^2+2R_0|V+\beta w|+\beta(|w|^2+R_0^2-1/4).
\]
It therefore suffices to establish the following two inequalities at
each center outside the local test.
\begin{equation}\label{eq:twotests}
    L+T\le 8/3,\qquad
    Z\exp\big(a(8/3-T+2\ip Vh+|h|^2)\big)>857/10.
\end{equation}
The first guarantees nonnegative slope $8/3-L-T$ in the exponent
of the lower bound as $s$ increases. The second gives strict
separation from \eqref{eq:massK} at $s=a$. Neither the choice of
hole nor the tilt needs to be optimal.

\section{An exact cover and the supporting inequalities}\label{sec:grid}

\subsection{Four reductions by stabilizers}\label{sec:stabilizers}
The grid can be written as $y=2Y/9$ with $Y\in E^6/9E^6$. Indeed
$K/2E^6$ has order 64, coprime to nine, so inclusion induces
$2E^6/18E^6\simeq K/9K$. Also $K\cap9E^6=9K$, since reduction
modulo two is unchanged by multiplication by nine. Matrix entries in
$E[1/2]$ therefore act on the coordinates $Y$ modulo nine using
$2^{-1}=5$. In particular the action on $y$ and the action computed
on $Y$ agree modulo $K$ after converting back to the grid.

Use the successive quotients $E^6/\delta^j E^6$, $0\le j\le4$,
where $\delta^4=9$. All the generators preserve this filtration,
including the conjugate-linear one since
$\overline{\delta}=-\delta$. Given a representative $p$ at level $j$,
the 729 children are
\[
        X_t=p+\delta^j t,\qquad t\in\{0,1,-1\}^6 .
\]
Begin with $p=0$. For each matrix $g$ preserving the parent class,
the permutation of children in row notation is
\[
       t\longmapsto\big((X_tg-p)/\delta^j\bmod\delta\big).
\]
In the program reduce $X_tg-p$ modulo nine, divide $j$ times by
$\delta$ using $-\delta/3$, and then take residues. At each division
the numerator is checked for divisibility, and the resulting lists are
checked to be permutations. The digit order $0,1,-1$ corresponds to
indices $0,1,2$ in base three.

Traverse each orbit in breadth-first order, retaining the first
child as its representative. Keep matrices for the words $f_i$ sending
that child to child $i$ and for their inverses. When $g$ sends $i$ to
an already reached $l$, the word $f_i g f_l^{-1}$ stabilizes the
representative. These products and their inverses, reduced modulo
nine, supply the generators for the next level. The verifier also
checks directly that the retained stabilizers fix that child.
It is unnecessary to find the whole stabilizer. Replacing a list by
words in it can only refine the orbits.

For reproducibility, the first list in \texttt{grid.py} consists of
the reflections in enumeration order, the conjugation with exchange,
and $R$. When there are more than twelve matrices $G_0,\ldots,G_{m-1}$,
use the twelve products
\[
 G_t\prod_{i=1}^5 G_{(37t+71i^2+t^2 i)\bmod m},
                   \qquad 0\le t<12 ,
\]
in increasing order of $i$. At later levels retain distinct
nonidentity stabilizer words in order of discovery before applying
this shortening rule. The choice only affects the efficiency.

If a parent represents $b$ classes, multiply $b$ by the current orbit
size for each retained child. Indeed the full fibers above each of
the $b$ classes may be carried back bijectively to the representative
fiber, which is partitioned by the computed orbits. This proves
coverage by induction, even when we discard symmetries. The counts are
\[
 \begin{array}{c|rrrr}
 \toprule
 j&1&2&3&4\\ \midrule
 \text{representatives}&4&15&272&27696\\
 \text{represented classes}&729&729^2&729^3&729^4\\ \bottomrule
 \end{array}
\]
The last total is $729^4=9^{12}$. The symmetries preserve distances,
the potential and the full set of hole lifts. It suffices to certify
the balls at the retained centers.

\subsection{Hole selection and lower masses}
We give details of the integer implementation in \texttt{support.py}.
Every estimate below is one-sided or has an explicit error allowance.
Use $d=9$, the denominator of the grid, and represent components
in the Eisenstein basis. For a center $y=2Y/d$ select a nearby hole
of the form
\[
         c=l+2\delta k/3,\qquad l\in K,\quad
         k\in\{0,1,-1\}^6,\quad \wt(k)=2\ \text{or}\ 5 .
\]
For each coordinate and each residue of $l$ modulo two, minimize the
squared difference over its two coefficients in $[-3,5]$ separately
for $k_i=0$ and $k_i=\pm1$. For each word, sort the six costs of
changing a zero to a nonzero $k_i$, taking the two or five cheapest.
Keep the smallest of the resulting totals, breaking ties in enumeration
order. The code checks $\delta c\in K$ and the residue weight directly.
Store $w=y-c=U/(3d)$ exactly. If the upper bound for $|w|+R_0$
is at most $1/2$, the whole ball is covered by
Section~\ref{sec:innerK}. That argument gives equality only at the
hole itself.

Start with $h=0$. In later trials the coordinates of $h$ are multiples
of $1/9000$. For each coordinate $i$ and each residue modulo two,
enumerate $v_i$ with both coefficients in $[-6,6]$. In the first
trial use squared distances $|y_i-v_i|^2\le9$. In later trials round
$|y_i+h_i-v_i|^2$ up to a multiple of $1/1000$ and omit values at
least nine. In either case, for the retained square $b$ use a lower
weight for $\exp(-ab)$ in units of $1/S$ with $S=10^8$.

The common exponential routine computes a lower bound for $\exp(x)$
by the Taylor polynomial of degree 35 at $x/32$, then five squarings.
The degree-36 remainder is nonnegative for either sign of $x$.
Check positivity of the polynomial and floor at scale $100S$. After
each square floor again at this scale, finally converting down to
scale $S$. All discarded terms have nonnegative mass.

For each word of the code let $m_i$ be the sum of the integer weights
in coordinate $i$ at that word's residue. Form
$P_1=m_1$, $P_j=\lfloor P_{j-1}m_j/S\rfloor$ for $2\le j\le6$.
A word of final mass zero is omitted. Within any other word use
\emph{the original conditional product distribution}. That is, if
the individual integer weights are $b_i(v_i)$, set
\[
       p_v=\frac{P_6}{S}\prod_{i=1}^6\frac{b_i(v_i)}{m_i}
       \le \prod_{i=1}^6\frac{b_i(v_i)}S
       \le \e^{-a|y+h-v|^2}.
\]
Consequently $Z=\sum_{\rm words}P_6/S$ is exact for the chosen
weights, and the conditional means use the original denominators
$m_i$. This distinction matters for signed components.

\subsection{Rounding the two tests}\label{sec:roundK}
Let $D_0=10^6$. Denote approximations by hats, as real quantities in
units $1/D_0$. Compute each conditional mean of a component of
$d(y_i-v_i)$ by flooring at scale $10^4$, including for negative
components. Compute the conditional means of $d^2|y_i-v_i|^2$ by
rounding \emph{up} at the same scale. Take their weighted sums
with the integer word masses $P_6$, divide by the total integer
mass and by $d$ or $d^2$ as appropriate, and floor at scale $D_0$.
For the resulting $\widehat V,\widehat L$,
\begin{equation}\label{eq:errV}
 |\widehat V-V|<56/D_0,\qquad L\le\widehat L+1/D_0.
\end{equation}
The component error is less than $1/(9\cdot10^4)+1/D_0<13/D_0$.
If both components of each block have error at most $b$, their
combined norm is at most $\sqrt{18}\,b$. The same argument gives
$|h-\widehat h|<5/D_0$ for the componentwise floor of the tilt.
We check $|\widehat V|\le1$ and $|\widehat h|\le1/3$.

For a scalar or componentwise floor at scale $D_0$ write $[\,\cdot\,]$,
and put $Q_0=[R_0^2]$ and
$w_2=\lceil D_0|w|^2\rceil/D_0$. Norms of stored vectors use the
upper square root $(\lfloor\sqrt{n}\rfloor+1)/D_0$ for squared norm
$n/D_0^2$. Denote this operation by $\mathcal N$. The local ball test
uses the same upper root on $w_2$. For $\beta=j/60$, $0\le j\le60$,
take the least computed value of
\[
   \widehat T_\beta=Q_0+
        [2R_0\mathcal N(\widehat V+[\beta w])]
         +[\beta(w_2+Q_0-1/4)] .
\]
Write $\widehat T$ for this value and $T$ for the true bound at
the selected $\beta$. The extra component floors in $[\beta w]$
cost at most $5/D_0$ in norm. The scalar floors, including the two
uses of $Q_0$, lose at most $4/D_0$. Thus
\[
              T-\widehat T\le(2R_0\cdot61+4)/D_0<27/D_0 .
\]
For $H=2\ip Vh+|h|^2$ use
$\widehat H=[|\widehat V+\widehat h|^2-|\widehat V|^2]$.
By Cauchy--Schwarz the absolute error before this final floor,
in units $1/D_0$, is at most
\[
  2\cdot56/3+2\cdot5+2\cdot56\cdot5/D_0+10/3+25/D_0<60.
\]
The final floor helps the required lower bound. Adding $200/D_0$
to $\widehat T$ therefore covers all errors in each of the two tests,
including \eqref{eq:errV}.

In detail, require
$\widehat L+\widehat T+200/D_0\le[8/3]$.
Round the corrected cost
$\widehat T+200/D_0-\widehat H$ to the next strictly larger multiple
$b$ of $1/1000$. Use the exponential lower bound above on
$a(8/3-b)$, multiply by $Z$ and floor in hundredths. Require the
resulting integer to exceed 8570. These two checks imply
\eqref{eq:twotests}. A failed trial may be repeated with any new
tilt. The implementation maintains a trial vector initially zero,
adds $[(\widehat V+[\beta w])/4]$ after a failure, and rounds
the updated vector to the nearest multiple of $1/9000$ to select
$h$ (ties upward). All weights and both tests are then recomputed.

\subsection{Integer ranges and completion}
The block sums are checked to be at most $11S/10$, so partial products
in units of $1/S$ are below $2S$ and each product before division is
below $2S^2$. The component numerators of $d(y_i-v_i)$ have magnitude
at most 70. Retained terms have distance at $y_i$ at most
$3+1/3+5/D_0$, so the corresponding squared norms scaled by $d^2$
are below 1000. Before the conditional divisions the block entries
have magnitude below $2\cdot10^{12}$. The subsequent accumulation is
bounded by $64\cdot2S\cdot6\cdot10^7<10^{18}$. The actual absolute
bound $9\cdot10^{16}$ is checked strictly before multiplication by
100, so even this multiplication fits signed 64-bit integers.
The grid numerators satisfy $0\le Y_i<9$ componentwise and
$|U_i|<1000$ componentwise. In particular the squared norms with
scale $D_0^2$ also fit. For example each component of
$D_0(\widehat V+[\beta w])$ is bounded by $40D_0$, giving a squared
norm below $18(40D_0)^2$. The operations on the shell and orbit
matrices have much smaller entries. The exponential calculation and
the final mass products use arbitrary-precision integers.

The complete output for the three successive trials is given below.
The last column is the smallest integer mass score outside the local
balls, including rejected trials.
\[
 \begin{array}{r|rrrr}
 \toprule
 \text{trial}&\text{centers}&\text{local}&\text{unresolved}&
      \text{least score}\\ \midrule
 0&27696&13&2384&8003\\
 1&2384&0&2&8562\\
 2&2&0&0&8684\\ \bottomrule
 \end{array}
\]
All balls have therefore been accounted for. The inner balls give
quadratic growth around every hole. On the complement, the slope
test propagates strict comparison to every $s\ge57/20$.
The two ranges meet at this endpoint, completing the proof of
Theorem~\ref{thm:K} and hence of Corollary~\ref{cor:zeta}.

\section{Reproducing the finite calculations}\label{sec:replay}
Run \texttt{python -B verify\_certificates.py} in the accompanying
source directory with Python and NumPy. All data are generated from
the displayed lattices. The checks are deterministic and use integer
arrays, arbitrary-precision integers and rational numbers. No
external tables or solver outputs are read.
\begin{itemize}[leftmargin=1.5em]
\item \texttt{e6\_dual.py} enumerates the root shells and the orbit
keys, verifies the polynomial and moment estimates and recursively
tests the simplex boxes in Sections~\ref{sec:egeometry}--\ref{sec:efourier}.
\item \texttt{coxeter\_todd.py} constructs the lattice generators,
enumerates shells and residue orbits, tests the tensors in
Section~\ref{sec:kgeometry} and computes the series through 64.
\item \texttt{relations.py} checks the difference counts, the
multiplication table, eigenvalues and polynomial bounds in
Sections~\ref{sec:algebra} and~\ref{sec:ktail}, and the scalar
inequalities for the steep range.
\item \texttt{grid.py} implements Section~\ref{sec:stabilizers}.
The resulting centers go directly to \texttt{support.py} for the
ball estimates and both supporting inequalities.
\end{itemize}
All assertions precede the printed summary. The computations certify
the finite statements used in the proofs. The analytic reductions,
including the passage from vertices to boxes and the extension from
one scale to a half-line, are proved above.

\end{document}